\documentclass[reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amssymb,mathtools}
\usepackage{enumitem}
\usepackage[
  hidelinks,
  pdftitle={Nonexpansiveness of the Quadratic Wasserstein Projection onto Densities Bounded by One},
  pdfauthor={Weiming Zhang}
]{hyperref}

\allowdisplaybreaks
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]            
\newtheorem{proposition}[theorem]{Proposition}    
\newtheorem{lemma}[theorem]{Lemma}                

\theoremstyle{definition}

\theoremstyle{remark}
\providecommand{\Rd}{\mathbb R^d} 
\providecommand{\Ptwo}{\mathcal P_2} 
\providecommand{\capset}{K_d} 
\providecommand{\torus}[1]{X_{#1}} 
\providecommand{\tdist}[1]{W_{2,\torus{#1}}} 
\providecommand{\res}[2]{J_{#1,#2}} 
\providecommand{\prU}{\mathsf p} 
\providecommand{\Id}{\mathrm{Id}} 

\title[Wasserstein projection onto densities bounded by one]{Nonexpansiveness of the Quadratic Wasserstein Projection onto Densities Bounded by One}
\author{Weiming Zhang}
\date{}

\begin{document}

\begin{abstract}
The quadratic Wasserstein projection onto probability densities bounded
by one is nonexpansive in every Euclidean dimension \(d\ge2\).
The result holds for all probability measures of finite second moment,
including singular measures. We prove nonexpansiveness by showing that penalized
minimization on flat tori does not increase the speed of a smooth input
curve in the Wasserstein metric. One is the best
constant that holds uniformly over the expanding-torus approximations
used to recover the hard density constraint.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}\label{sec:01-introduction}

A density constraint limits how much probability a region can hold. Given
a Borel probability measure \(\mu\) on \(\Rd\) with finite second moment,
let \(P\mu\) be the probability measure of density at most one nearest to
\(\mu\) in quadratic Wasserstein distance \(W_2\). This operation redistributes
mass so as to minimize the mean squared distance it travels.
This projection is the correction step in the crowd-motion scheme of
Maury, Roudneff-Chupin, Santambrogio and Venel. It restores the density
bound after pedestrians move with their desired velocity%
~\cite{maury2011}.
The stability question asks how the optimal redistribution changes when
its input changes.

For absolutely continuous inputs on a bounded convex domain,
Roudneff-Chupin proved continuity of the projection and a local
\(1/2\)-H\"older estimate~\cite[Proposition~2.3.4 and Remark~2.3.5]{roudneff2011}.
De Philippis, M\'esz\'aros, Santambrogio and Velichkov proved this estimate
for general inputs and asked whether the projection is \(1\)-Lipschitz%
~\cite[\S5]{dephilippis2015}.
Adve and M\'esz\'aros bounded the squared Wasserstein distance between
two projections by the quadratic cost of an input coupling constructed from an optimal coupling of
the outputs. This proves the sharp inequality in one dimension, and in
any dimension when one input is a point mass. Their planar example
shows that the constructed input coupling can have strictly larger
cost than the minimum~\cite{adve2025}.
Di Marino, Farinelli and Naldi obtained the bound for inputs related
by a translation and a positive scalar dilation, and a local
H\"older estimate for a broader class of proximal maps%
~\cite[Proposition~3.23 and Theorem~4.3]{dimarino2026}.
For a proximal step of an energy convex along generalized geodesics,
Carlen and Craig obtained a contraction estimate for \(W_2^2\) augmented
by terms involving the squared metric slopes of the energy%
~\cite[Theorem~1.3]{carlen2013}.

Write \(\Ptwo(\Rd)\) for these finite-second-moment probabilities and
\(\capset\) for those with Lebesgue density bounded above by one.
We prove the following sharp comparison.
\begin{theorem}\label{thm:main}
For every \(d\ge2\) and all \(\mu,\nu\in\Ptwo(\Rd)\), the quadratic
Wasserstein projection onto \(\capset\) satisfies
\[
                 W_2(P\mu,P\nu)\le W_2(\mu,\nu).
\]
\end{theorem}
We prove Theorem~\ref{thm:main} at the end of Section~\ref{sec:05-limit}.
The inputs may have atoms or unbounded
support. In particular the conclusion applies throughout the Euclidean
plane. Any two distinct admissible densities give equality, since each
is its own projection.

We follow the speed of a minimizing density as its input moves along
a shortest Wasserstein path. First we replace the cap by an internal-energy
penalty on a flat torus. Its integrand is smooth on \((0,\infty)\) and
extends continuously to zero. Periodic optimal transport
regularity gives a differentiable optimal map \(T\) from the minimizer
back to the input (Theorem~\ref{thm:periodic-transport} below).
An adjoint elliptic equation turns an output test into a gradient at
the input. After pulling the gradient back by \(T\), its derivative
is the product of a symmetric matrix and a positive-definite matrix.
It therefore has real eigenvalues. This gives the sign in the energy
identity that bounds the output speed by the input speed. The bound
has constant one at every period and every penalty used to approximate
the cap.

Section~\ref{sec:02-notation} fixes the distance and volume
conventions. Section~\ref{sec:03-minimizers} constructs the smooth
minimizers and shows how they depend on the input.
Section~\ref{sec:04-speed} proves the differential estimate.
Section~\ref{sec:05-limit} recovers the hard constraint and the
Euclidean transport cost in a single limit.

\section{Setting and notation}\label{sec:02-notation}
For a Euclidean space or a flat torus \(X\) with distance \(d_X\), let
\(\Ptwo(X)\) be its Borel probability measures with finite second moment.
If \(\Pi(\mu,\nu)\) is the set of their couplings, write
\[
 W_{2,X}^2(\mu,\nu)=\inf_{\gamma\in\Pi(\mu,\nu)}
              \int d_X(x,y)^2\,d\gamma(x,y).
\]
We use \(W_2\) on \(\Rd\) and \(\tdist{L}\) on
\(\torus{L}=\Rd/(L\mathbb Z^d)\), \(L>0\). The flat distance is the minimum
Euclidean distance between lifts. Volume \(dx\) on \(\torus{L}\) has mass \(L^d\).
For a measurable map \(T\), \(T_\#\mu\) denotes pushforward.
A density \(r\) represents the measure \(r\,dx\).

Let \(\capset=\{\rho\,dx\in\Ptwo(\Rd):0\leq\rho\leq1\text{ a.e.}\}\).
Its metric projection is denoted by \(P\).
For an internal energy density \(U\) and a probability density \(f\) on
\(\torus{L}\), write \(\res{L}{U}f\) for the minimizing density, when unique, of
\[
 r\longmapsto \tfrac12\tdist{L}^2(r\,dx,f\,dx)+\int_{\torus{L}}U(r)\,dx .
\]
This is the unit-time-step version of the variational scheme introduced
by Jordan, Kinderlehrer and Otto for the Fokker--Planck equation%
~\cite{jordan1998}.
We write \(\prU(z)=zU'(z)-U(z)\).
For a vector field \(W\), \(DW=(\partial_jW_i)_{ij}\). The metric speed
of a curve \(\sigma_t\) is the limit of \(W_{2,X}(\sigma_{t+h},\sigma_t)/|h|\)
when it exists.

\section{Smooth periodic minimizers}\label{sec:03-minimizers}
We write \([x]\) for the class of \(x\in\Rd\) in \(\torus{L}\) and
identify functions on the torus with their periodic lifts. We construct
the minimizing density \(r\) and identify \(U'(r)\) as the periodic part
of its convex transport potential. Cordero-Erausquin constructed the convex lift for periodic
transport~\cite[Theorem~1]{cordero1999}. For regularity on the unit flat
torus, we use the following result of Manole, Balakrishnan, Niles-Weed and
Wasserman~\cite{manole2024}.

\begin{theorem}[Periodic optimal transport regularity]\label{thm:periodic-transport}
Let \(s>0\) be nonintegral. On the unit flat torus, let two probability
densities of class \(C^s\) be bounded above and bounded away from zero.
Their optimal quadratic transport map has a lift \(\nabla\Phi\), where
\(\Phi\in C^{s+2}_{\mathrm{loc}}(\Rd)\) is convex and
\(\Phi-|\cdot|^2/2\) descends to a function in \(C^{s+2}(\torus{1})\).
The lift realizes shortest displacement
almost everywhere. With source \(a\) and destination \(b\), it satisfies
\(b(\nabla\Phi)\det D^2\Phi=a\).
\end{theorem}

The same conclusion holds at period \(L\). The change of variables
\(z=x/L\) takes each density \(a\) to \(L^da(Lz)\) and divides the
quadratic cost by \(L^2\). If \(\Phi_1\) is the potential at unit period,
the potential at period \(L\) is \(x\mapsto L^2\Phi_1(x/L)\).

\begin{proposition}\label{prop:smooth-minimizers}
Let \(L>0\) and \(U\in C([0,\infty))\cap C^\infty((0,\infty))\) satisfy
\(U''>0\) and \(U'((0,\infty))=\mathbb R\).
For every smooth positive probability density \(f\) on \(\torus{L}\),
\(r=\res{L}{U}f\) exists, is unique, and is smooth and positive.
The lift \(T(x)=x+\nabla U'(r(x))\) has positive-definite derivative
and induces an optimal diffeomorphism carrying \(r\,dx\) to \(f\,dx\).
For every jointly smooth positive path of input densities, the minimizing
density is jointly smooth in time and space.
Any two smooth positive input densities on \(\torus{L}\) admit a smooth
positive displacement interpolation of length equal to their distance,
extending as a smooth positive path to an open interval containing \([0,1]\).
\end{proposition}

The mass constraint fixes the additive constant in \(q=U'(r)\), since
\((U')^{-1}(q)\) must integrate to one. The derivative of this inverse
function supplies the positive zero-order term when the input varies.

\begin{proof}
We recover the density from a maximizer of the transport semidual and use
the equality condition to identify its convex lift. The Jacobian equation
of the lift gives smooth dependence on the input along a path. Interpolating
the optimal displacement between two inputs gives the geodesic.

\smallskip\noindent\emph{Attainment of the semidual.}
Put \(c(x,y)=d_{\torus{L}}(x,y)^2/2\) and \(G=(U')^{-1}\).
For each \(b\in\mathbb R\), the maximum of \(bz-U(z)\) over \(z\ge0\)
is attained uniquely at \(z=G(b)>0\). Thus the convex conjugate
\(U^*(b)=bG(b)-U(G(b))\) satisfies \((U^*)'=G\).
For a continuous function \(w\) on \(\torus{L}\) define
\[
 Qw(y)=\min_x\{c(x,y)+w(x)\},\qquad
 \mathcal D(w)=\int Qw(y)f(y)\,dy-\int U^*(w(x))\,dx .
\]
For any probability density \(\rho\) and any coupling \(\gamma\) of
\(\rho\,dx\) and \(f\,dx\), the difference
\begin{equation}\label{eq:minimizers-dual-gap}
\begin{aligned}
 \int c\,d\gamma+\int U(\rho)\,dx-\mathcal D(w)
   &=\int \bigl(c(x,y)+w(x)-Qw(y)\bigr)\,d\gamma(x,y)\\
   &\quad+\int \bigl(U(\rho)+U^*(w)-\rho w\bigr)\,dx
\end{aligned}
\end{equation}
is a sum of two nonnegative terms. Taking \(\rho=L^{-d}\) bounds
\(\sup_w\mathcal D(w)\) from above.

Set \(w^\sharp(x)=\max_y\{Qw(y)-c(x,y)\}\). Then \(w^\sharp\le w\),
while \(w^\sharp(x)+c(x,y)\ge Qw(y)\) for every \(x,y\). These inequalities
give \(Qw^\sharp=Qw\). Since \(U^*\) is increasing, replacing \(w\) by
\(w^\sharp\) can only increase \(\mathcal D\). The functions \(c(\cdot,y)\)
have Lipschitz constant at most \(\operatorname{diam}(\torus{L})\), so
the same bound holds for \(w^\sharp\). A constant shift preserves its
maximum representation. The derivative of \(\mathcal D(w^\sharp+b)\)
with respect to \(b\) is
\[
  1-\int G(w^\sharp+b)\,dx .
\]
As \(b\) increases, the integral increases strictly from zero to infinity.
At the maximizing shift it equals one. The range of the shifted function
therefore contains \(U'(L^{-d})\). With this normalization the Lipschitz
bound also gives a uniform bound on its values. A maximizing sequence
so chosen has a uniformly convergent subsequence. Both transforms,
the minimum defining \(Q\) and the reverse maximum, are nonexpansive in
the uniform norm. Hence the limit \(q\) maximizes \(\mathcal D\) over all
continuous functions and satisfies
\[
  \psi=Qq,\qquad q(x)=\max_y\{\psi(y)-c(x,y)\}.
\]

\smallskip\noindent\emph{Recovery of the density.}
The function \(\psi\) is Lipschitz by the same cost bound. At a
differentiability point of its lift, say \(y\in\Rd\), let \(x\) minimize
the expression for \(Qq([y])\) and choose any representative \(x'\) of
\(x\) nearest to \(y\). The function \(z\mapsto q(x)+|z-x'|^2/2\)
touches \(\psi\) from above at \(y\). Thus \(x'=y-\nabla\psi(y)\),
and the minimizing class \(S([y])=[y-\nabla\psi(y)]\) is unique for
\(f\,dy\)-almost every \([y]\).

For continuous \(\eta\), minimizers for \(Q(q+\varepsilon\eta)(y)\)
converge to \(S(y)\) at every such point, since compactness and uniform
convergence make each limit point a minimizer at \(\varepsilon=0\).
Testing the two minima against each other's minimizers bounds the
difference quotient between the two corresponding values of \(\eta\).
It converges to \(\eta(S(y))\) and is bounded by \(\|\eta\|_\infty\).
Differentiating \(\mathcal D(q+\varepsilon\eta)\) at its maximum gives
\[
 \int \eta(S(y)) f(y)\,dy=\int \eta(x)G(q(x))\,dx .
\]
Consequently \(r=G(q)\) is a probability density, Lipschitz and bounded
away from zero, and \((S,\Id)_\#(f\,dy)\) couples \(r\,dx\) to \(f\,dx\).
For this coupling and \(w=q\), both terms in \eqref{eq:minimizers-dual-gap}
vanish. Thus \(r\) minimizes the resolvent functional and the coupling is
optimal. Any minimizing density must make the second term vanish, which
forces it to equal \(G(q)\) almost everywhere. For every optimal coupling
of \(r\,dx\) and \(f\,dx\), the first term vanishes as well, so
\(c(x,y)+q(x)=\psi(y)\) almost everywhere for that coupling.

\smallskip\noindent\emph{Identification and regularity of the lift.}
Writing the maximum that defines \(q\) over all representatives of the
destination gives
\[
 \Phi(x)=\tfrac12|x|^2+q(x)
        =\sup_{z\in\Rd}\{x\cdot z-\tfrac12|z|^2+\psi([z])\}.
\]
In particular \(\Phi\) is convex. If \(([x],y)\) is a pair with
\(c([x],y)+q(x)=\psi(y)\), every representative of \(y\) nearest to \(x\)
attains this supremum. At a differentiability point of \(\Phi\) the
slope of each such affine function equals \(\nabla\Phi(x)\).
Apply Theorem~\ref{thm:periodic-transport} with source \(r\), destination
\(f\), and \(s=1/2\). Its lift induces an optimal coupling and selects
a shortest representative almost everywhere. By the equality just proved,
that representative is \(\nabla\Phi(x)\) for \(r\,dx\)-almost every \(x\).
Since \(r\) is bounded below, the two convex potentials have the same
gradient Lebesgue-almost everywhere and differ by a constant.

It follows that \(q\) is \(C^{2+1/2}\), hence so is \(r=G(q)\).
Applying the same theorem successively at \(s=2j+1/2\), \(j=1,2,\ldots\),
gives smoothness of \(q\) and \(r\). Put \(T=\nabla\Phi\) and
\(H=DT=I+D^2q\). The Jacobian equation reads
\begin{equation}\label{eq:minimizers-jacobian}
 f(T)\det H=G(q).
\end{equation}
Convexity gives \(H\ge0\), and \eqref{eq:minimizers-jacobian} gives
\(\det H>0\). For every \(z\in\Rd\) the strictly convex function
\(\Phi(x)-z\cdot x\) is coercive since \(q\) is bounded. Its unique
minimizer is the unique solution of \(T(x)=z\). The inverse is smooth
because \(H>0\). Equivariance under lattice translations gives the claimed
optimal diffeomorphism on \(\torus{L}\).

\smallskip\noindent\emph{Linearization along an input path.}
Let \(f_t\) be the given path and use subscripts \(t\) for the minimizing
density \(r_t\), its potential \(q_t\), and the associated \(T_t,H_t\).
In the periodic Sobolev spaces fix an integer \(k>d/2+1\). For
\(w\in H^{k+2}(\torus{L})\) with \(I+D^2w>0\), set
\[
 F(t,w)(x)=f_t(x+\nabla w(x))\det(I+D^2w(x))-G(w(x)).
\]
This defines a smooth map to \(H^k(\torus{L})\) on an open set.
Indeed \(H^k\) embeds in \(C^0\) and is an algebra. The determinant is
a polynomial, and the Sobolev chain rule and Taylor's formula give
smooth superposition with \(G\) and with the smooth periodic \(f_t\).
Equation~\eqref{eq:minimizers-jacobian} gives \(F(t,q_t)=0\) for each
fixed \(t\).

With \(\operatorname{cof}\) denoting the cofactor matrix, put
\[
 B_t=f_t(T_t)\operatorname{cof}H_t=r_t H_t^{-1},\qquad
 a_t=G'(q_t)=1/U''(r_t).
\]
The columns of \(\operatorname{cof}H_t\) are divergence free. Expanding
their minors, the terms in which a derivative hits a Hessian entry
cancel in pairs by symmetry of third derivatives and antisymmetry of the
minor. Since \(H_t\operatorname{cof}H_t=(\det H_t)I\), differentiating
the other factor gives
\(\sum_i\partial_i(B_t)_{ij}=(\det H_t)(\partial_j f_t)(T_t)\).
The variations of the determinant and of its density factor thus combine
to give
\[
 D_wF(t,q_t)h=\operatorname{div}(B_t\nabla h)-a_t h .
\]

\smallskip\noindent\emph{Coercivity and smooth dependence.}
Fix \(t\) and write \(A=-D_wF(t,q_t)\). The smooth coefficients satisfy
\(B_t\ge\lambda I\) and \(a_t\ge\lambda\) on \(\torus{L}\) for some
\(\lambda>0\). Hence
\[
 \int\bigl(\nabla h\cdot B_t\nabla h+a_t h^2\bigr)\,dx
       \ge\lambda\|h\|_{H^1}^2 .
\]
For \(g\in L^2\), minimizing half this quadratic form minus
\(\int gh\,dx\) on \(H^1\) gives a unique weak solution of \(Ah=g\)
with \(\|h\|_{H^1}\le\lambda^{-1}\|g\|_{L^2}\).
For a coordinate vector \(e_i\) put
\(D_\delta v=(v(\cdot+\delta e_i)-v)/\delta\).
Take the difference quotient of the weak equation and test with
\(D_\delta h\). The translated coefficients have the same coercivity
bound, and their difference quotients are uniformly bounded. This yields
\[
 \lambda\|D_\delta h\|_{H^1}^2
 \le C\|h\|_{H^1}\|D_\delta h\|_{H^1}
      +\|g\|_{L^2}\|\partial_iD_\delta h\|_{L^2}.
\]
The last term uses discrete integration by parts and
\(\|D_{-\delta}v\|_{L^2}\le\|\partial_i v\|_{L^2}\), obtained by
averaging translates of \(\partial_i v\). Weak compactness as
\(\delta\to0\) gives \(\|h\|_{H^2}\le C\|g\|_{L^2}\).
For \(g\in H^j\), \(j\ge1\), the preceding order gives
\(h\in H^{j+1}\). Commuting \(j\) derivatives through \(A\) puts at
least one derivative on a smooth coefficient in each error term and at
most \(j+1\) on \(h\). Applying the \(H^2\) estimate to the derivatives
of order \(j\) therefore gives \(\|h\|_{H^{j+2}}\le C_j\|g\|_{H^j}\)
by induction. In particular \(A:H^{k+2}\to H^k\) is an isomorphism.

At each parameter value the implicit function theorem now gives a smooth
local branch of \(F(t,w)=0\) in \(H^{k+2}\) with \(I+D^2w>0\).
To identify it, let \(w_1,w_2\) be two solutions at the same \(t\) with
this positivity. At a maximum of \(w_1-w_2\) their gradients agree and
\(I+D^2w_1\le I+D^2w_2\). Their determinants are ordered there, so the
equation gives \(G(w_1)\le G(w_2)\). Since \(G\) increases strictly,
the maximum is at most zero. Interchanging the solutions proves equality.
Thus the branch equals \(q_t\). Taking arbitrarily large \(k\) and using
Sobolev embedding gives joint smoothness of \(q_t\) and \(r_t=G(q_t)\).
With dots denoting time derivatives at fixed spatial argument,
differentiating \(F(t,q_t)=0\) gives
\[
 -\operatorname{div}(r_tH_t^{-1}\nabla\dot q_t)+G'(q_t)\dot q_t
     =\dot f_t(T_t)\det H_t .
\]

\smallskip\noindent\emph{The input geodesic.}
For smooth positive endpoints \(f_0,f_1\), take the optimal lift
\(\Id+\nabla p\) of Theorem~\ref{thm:periodic-transport} at \(s=1/2\),
with \(p\) periodic. For \(y=x+\nabla p(x)\), convexity of
\(|\cdot|^2/2+p\) makes \(x\) a minimizer of
\(z\mapsto p(z)+|z-y|^2/2\) on \(\Rd\). Thus
\(p(x)+c([x],[y])=Qp([y])\) on its graph. Every optimal coupling of
the endpoints gives the same integral to \(c+p-Qp\), so this nonnegative
function vanishes almost everywhere for each such coupling. At a pair
where it vanishes, take any representative \(y'\) of the destination
nearest to the source lift \(x\). Then \(p(z)+|z-y'|^2/2\) attains its
minimum at \(x\), giving \(y'=x+\nabla p(x)\). The theorem at higher
nonintegral exponents therefore gives the same lift almost everywhere,
hence everywhere by continuity and positivity of \(f_0\). It follows
that \(p\) is smooth.
By convexity and the positive Jacobian, \(I+D^2p\) is positive definite.
Set \(M_t(x)=x+t\nabla p(x)\). Its derivative
\[
 DM_t=(1-t)I+t(I+D^2p)
\]
has a uniform positive lower bound for \(0\le t\le1\), hence also on
a slightly larger open interval by compactness. The strictly convex
potential \(|x|^2/2+tp(x)\) gives a global inverse for \(M_t\) by the
same minimization argument as for \(T\). The inverse depends smoothly
on \((t,x)\) by the inverse function theorem. The pushforward of
\(f_0\,dx\) under \(M_t\) therefore has a smooth positive density
\(f_t\) throughout this interval, given by
\(f_t(M_t(x))\det DM_t(x)=f_0(x)\).

For \(0\le s\le t\le1\), the coupling induced by \((M_s,M_t)\) from
\(f_0\,dx\) gives
\[
 \tdist{L}^2(f_s\,dx,f_t\,dx)
 \le (t-s)^2\int |\nabla p|^2 f_0\,dx
 = (t-s)^2\tdist{L}^2(f_0\,dx,f_1\,dx).
\]
The equality uses optimality of the endpoint map and its shortest
displacements. Applying the triangle inequality through the times
\(0,s,t,1\) forces equality in the distance bound for each subinterval.
Thus the displacement interpolation has constant speed equal to the
endpoint distance and has that length.
\end{proof}
\section{The differential estimate}\label{sec:04-speed}

We use periodic volume on \(\torus{L}\) and write
\(\|V\|_\sigma^2=\int |V|^2\sigma\,dx\) for the squared norm of a vector
field against a density \(\sigma\).
For smooth immersed curves of positive densities on a compact Riemannian
manifold, Lott expressed Wasserstein length in terms of the gradient
velocity~\cite[Proposition~1]{lott2008}.
We use the pointwise speed formula on the flat torus, including at times
when the velocity vanishes.

\begin{lemma}\label{lem:speed-velocity}
Let \(d\ge1\), \(L>0\), and let \((\sigma_t)_{t\in J}\) be a jointly
smooth path of positive probability densities on \(\torus{L}\), with
\(J\) an open interval. Then the following hold.
\begin{enumerate}[label=(\roman*)]
\item For each \(t\in J\) there is a unique smooth function \(w_t\) of
zero spatial mean satisfying
\[
 -\operatorname{div}(\sigma_t\nabla w_t)=\partial_t\sigma_t .
\]
The metric speed of \(\sigma_t\,dx\) exists at \(t\) and equals
\(\|\nabla w_t\|_{\sigma_t}\).
\item For each compact interval \([b,c]\subset J\),
\[
 \tdist{L}(\sigma_b\,dx,\sigma_c\,dx)
 \le \int_b^c\|\nabla w_s\|_{\sigma_s}\,ds .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
We solve the continuity equation for a gradient velocity. Its flow gives
the upper bound for the distance, and its potential gives the lower bound
for the speed.

\emph{Existence and continuity of the velocity.}
Write \(\dot\sigma_t=\partial_t\sigma_t\). Since \(\int\dot\sigma_t\,dx=0\),
we minimize
\[
 \tfrac12\|\nabla w\|_{\sigma_t}^2-\int w\dot\sigma_t\,dx
\]
on the mean-zero subspace of periodic \(H^1\). The positive minimum of
\(\sigma_t\) and the Poincar\'e inequality give coercivity. Weak lower
semicontinuity and strict convexity give a unique minimizer \(w_t\).
Its Euler equation is the equation in~(i).

We give the spatial regularity estimate also for a matrix coefficient,
as this form occurs in the adjoint equation below. Let \(A\) be smooth,
symmetric and uniformly positive definite on \(\torus{L}\), and let
\(-\operatorname{div}(A\nabla z)=g\) weakly with \(z\in H^1\) and
\(g\in L^2\).
For a coordinate direction \(e_j\), write
\(\delta_h z=(z(\cdot+he_j)-z)/h\). The equation for \(\delta_h z\)
has coefficient \(A(\cdot+he_j)\) and right-hand side
\(\delta_h g+\operatorname{div}((\delta_h A)\nabla z)\).
Testing with the mean-zero function \(\delta_h z\) and using
\(\|\delta_h g\|_{H^{-1}}\le\|g\|_{L^2}\) gives a uniform \(H^1\) bound
on \(\delta_h z\), hence an \(H^2\) bound on \(z\).
After \(k\) spatial derivatives, the additional terms on the right are
divergences of coefficient derivatives times derivatives of \(z\) of order
at most \(k\). The difference quotients of these products are bounded in
\(L^2\) by a constant times \(\|z\|_{H^{k+1}}\). Induction gives
\begin{equation}\label{eq:speed-elliptic}
 \|z\|_{H^{k+2}}\le C_k\bigl(\|g\|_{H^k}+\|z\|_{H^1}\bigr),
 \qquad g\in H^k,\quad k=0,1,\ldots .
\end{equation}
For fixed \(L\) and \(d\), the constants are uniform given an ellipticity
lower bound and a \(C^{k+1}\) bound on \(A\).

Taking \(A=\sigma_t I\) gives spatial smoothness of \(w_t\) by Sobolev
embedding. The equation for \(w_s-w_t\) has coefficient \(\sigma_s I\)
and right-hand side
\[
 \dot\sigma_s-\dot\sigma_t+
 \operatorname{div}\bigl((\sigma_s-\sigma_t)\nabla w_t\bigr).
\]
This tends to zero in every \(H^k\) as \(s\to t\). Testing with \(w_s-w_t\)
first gives convergence to zero in \(H^1\), since \(\sigma_s\) has a
uniform positive lower bound near \(t\). Estimate~\eqref{eq:speed-elliptic}
and Sobolev embedding then give continuity of \(v_s=\nabla w_s\) in every
spatial \(C^k\) norm.

\emph{The flow bounds the distance.}
Let \(F_{b,s}\) be the flow of \(v_s\) with \(F_{b,b}=\Id\). The
continuity equation gives
\(\sigma_s(F_{b,s})\det DF_{b,s}=\sigma_b\) by differentiation in \(s\).
Thus \(F_{b,s}\) pushes \(\sigma_b\,dx\) to \(\sigma_s\,dx\). The distance
between the endpoints of each trajectory is at most its length. Using
the flow coupling and the integral triangle inequality gives
\[
 \tdist{L}(\sigma_b\,dx,\sigma_c\,dx)
 \le \left\|\int_b^c |v_s\circ F_{b,s}|\,ds\right\|_{L^2(\sigma_b\,dx)}
 \le \int_b^c\|v_s\|_{\sigma_s}\,ds .
\]
For fixed \(t\), set \(D_h=\tdist{L}(\sigma_t\,dx,\sigma_{t+h}\,dx)\).
Continuity of \(s\mapsto\|v_s\|_{\sigma_s}\) gives
\(\limsup_{h\to0}D_h/|h|\le\|v_t\|_{\sigma_t}\).

\emph{The potential gives the lower speed bound.}
For a pair \(x,y\) at flat distance \(\ell\), Taylor's formula along a
shortest straight lift gives
\[
 |w_t(y)-w_t(x)|\le |v_t(x)|\ell+\tfrac12\|D^2w_t\|_\infty\ell^2 .
\]
Integrating against a coupling of \(\sigma_t\,dx\) and
\(\sigma_{t+h}\,dx\), applying Cauchy--Schwarz, and taking the infimum
over couplings gives
\[
 \left|\int w_t(\sigma_{t+h}-\sigma_t)\,dx\right|
 \le \|v_t\|_{\sigma_t}D_h+\tfrac12\|D^2w_t\|_\infty D_h^2 .
\]
After division by \(|h|\), the left side tends to
\(\int w_t\dot\sigma_t\,dx=\|v_t\|_{\sigma_t}^2\). The flow bound gives
\(D_h=O(|h|)\), so the quadratic remainder vanishes in the limit.
If \(\|v_t\|_{\sigma_t}>0\), this gives
\(\liminf_{h\to0}D_h/|h|\ge\|v_t\|_{\sigma_t}\). If the norm vanishes,
the upper bound gives speed zero.
\end{proof}

The pressure assumptions in the next theorem are McCann's displacement
convexity condition for an internal energy~\cite[Theorem~2.2]{mccann1997}.
Indeed, \(z\prU'(z)=z^2U''(z)\), so these assumptions say that
\(z^{1/d-1}\prU(z)\) is nonnegative and nondecreasing on \((0,\infty)\).

\begin{theorem}\label{thm:speed}
Let \(U\in C^\infty((0,\infty))\) satisfy \(U''(z)>0\),
\(\prU(z)\ge0\), and \(z^2 U''(z)\ge(1-1/d)\prU(z)\) for \(z>0\).
Let \(r_t,f_t\) be positive probability densities on \(\torus{L}\),
jointly smooth in space and time for \(t\) in an open interval. Suppose that each
\(T_t=\Id+\nabla U'(r_t)\) has positive-definite derivative and induces
a diffeomorphism carrying \(r_t\,dx\) to \(f_t\,dx\).
Then the metric speeds exist and satisfy
\[
 |(r_\cdot\,dx)'|(t)\le |(f_\cdot\,dx)'|(t).
\]
For each compact interval \([b,c]\) in the parameter domain,
\(\tdist{L}(r_b\,dx,r_c\,dx)\le\int_b^c |(f_\cdot\,dx)'|(t)\,dt\).
\end{theorem}

\begin{proof}
We differentiate the pushforward to transfer a test of the output
derivative to the input. A pressure identity bounds the gradient of the
transferred test. Testing with the output velocity potential then compares
the two speeds.

\emph{The adjoint of the linearized pushforward.}
Fix \(t\) and write \(r=r_t\), \(f=f_t\), \(T=T_t\),
\(q=U'(r)\), \(a=U''(r)\), and \(H=DT=I+D^2q\). Dots denote time
derivatives at \(t\). For a smooth real test \(\psi\) on the input, set
\(u=\psi\circ T\) and \(W=H^{-1}\nabla u\). Since \(H\) is symmetric,
\(W=\nabla\psi\circ T\). Hold \(\psi\) fixed as \(s\) varies. Differentiating
\(\int\psi f_s\,dx=\int \psi(T_s)r_s\,dx\) at \(t\), using
\(\dot T=\nabla(a\dot r)\), and integrating by parts gives
\[
 \int\psi\dot f\,dx
 =\int u\dot r\,dx+\int rW\cdot\nabla(a\dot r)\,dx
 =\int \bigl[u-a\operatorname{div}(rW)\bigr]\dot r\,dx .
\]
Thus for a prescribed smooth real test \(\varphi\) of the output
derivative, the adjoint equation is
\begin{equation}\label{eq:speed-adjoint}
 u-a\operatorname{div}(rH^{-1}\nabla u)=\varphi .
\end{equation}
After division by \(a\), this is the Euler equation of the functional
\[
 z\longmapsto
 \tfrac12\int\left(r\nabla z\cdot H^{-1}\nabla z+\frac{z^2}{a}\right)dx
 -\int\frac{\varphi z}{a}\,dx .
\]
On the compact torus \(rH^{-1}\) is uniformly positive definite and
\(1/a\) has a positive minimum. The functional is coercive, weakly lower
semicontinuous and strictly convex on \(H^1\), so it has a unique minimizer
\(u\). Applying \eqref{eq:speed-elliptic} successively with \(A=rH^{-1}\)
and \(g=(\varphi-u)/a\) gives \(u\in C^\infty\). For this solution,
\(\psi=u\circ T^{-1}\) satisfies
\begin{equation}\label{eq:speed-pairing}
 \int \varphi\dot r\,dx=\int\psi\dot f\,dx,\qquad
 W=H^{-1}\nabla u=\nabla\psi\circ T .
\end{equation}

\emph{The pressure identity.}
Set \(\theta=\operatorname{div}W\) and \(\xi=\nabla r\cdot W\), so that
\(\operatorname{div}(rW)=\xi+r\theta\). Using \(\nabla u=HW\) in
\eqref{eq:speed-adjoint} and integrating by parts gives
\[
 \int r\nabla\varphi\cdot W\,dx
 =\int rW\cdot HW\,dx+\int a(\xi+r\theta)^2\,dx .
\]
For the Hessian part of \(H\), integrate the \(i\)-derivative in
\(\partial_i\partial_j q\) against \(rW_iW_j\) and sum over \(i,j\).
The derivative falls on each of \(r,W_i,W_j\) in turn. Using
\(\nabla q=a\nabla r\), we obtain
\[
 \int rW\cdot D^2q\,W\,dx
 =-\int\bigl(a\xi^2+ra\xi\theta+r\nabla q\cdot(DW)W\bigr)\,dx .
\]
Expanding the square and using \(\nabla\prU(r)=r\nabla q\) now gives
\[
 \int r\nabla\varphi\cdot W\,dx
 =\int\bigl(r|W|^2+r^2a\theta^2\bigr)\,dx
  +\int\nabla\prU(r)\cdot\bigl(\theta W-(DW)W\bigr)\,dx .
\]
The divergences of \(\theta W\) and \((DW)W\) both contain
\(W\cdot\nabla\theta\). Their remaining terms are \(\theta^2\) and
\(\sum_{i,j}\partial_j W_i\,\partial_i W_j=\operatorname{tr}((DW)^2)\),
respectively. A final periodic integration by parts yields
\begin{equation}\label{eq:speed-trace}
 \int r\nabla\varphi\cdot W\,dx
 =\int\Bigl[r|W|^2+\prU(r)\operatorname{tr}((DW)^2)
              +(r^2a-\prU(r))\theta^2\Bigr]\,dx .
\end{equation}

\emph{Sign of the trace terms.}
By \eqref{eq:speed-pairing}, \(DW=(D^2\psi\circ T)H\). Pointwise,
\[
 H^{1/2}DW H^{-1/2}=H^{1/2}(D^2\psi\circ T)H^{1/2}
\]
is symmetric. Its eigenvalues \(\lambda_1,\ldots,\lambda_d\) are real,
with \(\sum_i\lambda_i=\theta\) and
\(\sum_i\lambda_i^2=\operatorname{tr}((DW)^2)\). The two derivative
terms in \eqref{eq:speed-trace} therefore sum to
\[
 \prU(r)\sum_{i=1}^d(\lambda_i-\theta/d)^2
 +\bigl[r^2a-(1-1/d)\prU(r)\bigr]\theta^2\ge0
\]
by the pressure hypotheses. It follows from \eqref{eq:speed-trace} that
\[
 \|W\|_r^2\le\int r\nabla\varphi\cdot W\,dx
 \le\|\nabla\varphi\|_r\|W\|_r .
\]
Since \(T_\#(r\,dx)=f\,dx\), this gives
\(\|\nabla\psi\|_f=\|W\|_r\le\|\nabla\varphi\|_r\).

\emph{Comparison of the speeds.}
Let \(w_t^r,w_t^f\) be the velocity potentials of
Lemma~\ref{lem:speed-velocity} for the output and input paths,
respectively. Pairing~\eqref{eq:speed-pairing} and the equation for
\(w_t^f\) give, for every smooth spatial test \(\varphi\),
\[
 \left|\int\varphi\dot r\,dx\right|
 =\left|\int f\nabla\psi\cdot\nabla w_t^f\,dx\right|
 \le\|\nabla\varphi\|_r\,\|\nabla w_t^f\|_f .
\]
Taking \(\varphi=w_t^r\) at this time makes the left side
\(\|\nabla w_t^r\|_r^2\). Hence
\(\|\nabla w_t^r\|_r\le\|\nabla w_t^f\|_f\), including when the output
velocity vanishes. Part~(i) of Lemma~\ref{lem:speed-velocity} identifies
both norms with their metric speeds at \(t\). Part~(ii) applied to the
output path and the pointwise speed comparison give the asserted bound on
\([b,c]\).
\end{proof}
\section{Passage to the Euclidean density cap}\label{sec:05-limit}

For \(\mu\in\Ptwo(\Rd)\), we recover \(P\mu\) from the periodic resolvents
by letting the period and the exponent of the power penalty grow together.
To pass the distance estimate to the limit, we compare the transport costs
on bounded sets of both marginals.

\begin{theorem}[De Philippis--M\'esz\'aros--Santambrogio--Velichkov]\label{thm:existence}
For any \(\mu\in\Ptwo(\Rd)\) the minimizer of \(W_2(\mu,\eta)\) over
\(\eta\in\capset\) exists and is unique.
\end{theorem}

This specialization takes \(\Rd\) as the domain and one as the density
bound \cite[Proposition~5.2]{dephilippis2015}. Uniqueness will identify the
limit once we show that it attains the Euclidean projection cost.

\begin{lemma}\label{lem:limit-transport-cost}
Fix an integer \(d\ge1\), let \(n\) run through any sequence of integers
tending to infinity with \(n\ge2\), and let
\(i_n:\torus{n}\to[-n/2,n/2)^d\) select the representative of each class.
Let \(\alpha_n,\beta_n\) be probability measures on \(\torus{n}\).
If \((i_n)_\#\alpha_n\) and \((i_n)_\#\beta_n\) converge narrowly to
\(\alpha,\beta\in\Ptwo(\Rd)\), respectively, then
\[
 W_2^2(\alpha,\beta)\le\liminf_{n\to\infty}\tdist{n}^2(\alpha_n,\beta_n).
\]
\end{lemma}

\begin{proof}
Along a subsequence realizing the lower limit, lift an optimal coupling
of \(\alpha_n,\beta_n\) by \(i_n\times i_n\) and call the lifted plan
\(\gamma_n\). Its mass outside a product of compact sets is at most the
sum of the two marginal tails. Tightness of the lifted marginals thus
gives a further subsequence converging narrowly to a coupling
\(\gamma\in\Pi(\alpha,\beta)\).

For \(R>0\), let \(\chi_R(x)\) be one for \(|x|\le R\), zero for
\(|x|\ge 2R\), and linear in \(|x|\) between these radii. If \(n>8R\)
and \(\chi_R(x)\chi_R(y)>0\), each coordinate of \(x-y\) has absolute
value at most \(4R<n/2\). The Euclidean distance between these representatives
therefore equals their torus distance. It follows that the integral of
\(\chi_R(x)\chi_R(y)|x-y|^2\) against \(\gamma_n\) is at most
\(\tdist{n}^2(\alpha_n,\beta_n)\). Passing to the limit for this bounded
continuous integrand gives
\[
 \int \chi_R(x)\chi_R(y)|x-y|^2\,d\gamma(x,y)
 \le \liminf_{n\to\infty}\tdist{n}^2(\alpha_n,\beta_n).
\]
As \(R\to\infty\), the cutoffs increase to one. Monotone convergence
gives the same bound for the cost of \(\gamma\), which is at least
\(W_2^2(\alpha,\beta)\).
\end{proof}

Alexander, Kim and Yao compared a single power-penalized step with a
hard-congestion step for a drift energy and an initial density already
bounded by one~\cite{alexander2014}. Here the input can
be singular, and the period tends to infinity along with the exponent.

\begin{proposition}\label{prop:diagonal}
For \(n\ge2\) an integer, let \(U_n(z)=z^n/(n-1)+z\log z/n\), with
\(U_n(0)=0\), and let \(\pi_n:\Rd\to\torus{n}\) be the quotient.
For \(\mu\in\Ptwo(\Rd)\) let \(f_n^\mu\,dx\) be the law of
\(\pi_n(X+Z/n)\), with \(X\sim\mu\) and an independent standard Gaussian
vector \(Z\). Put \(r_n^\mu=\res{n}{U_n}f_n^\mu\).
The lifts of \(r_n^\mu\,dx\) to \([-n/2,n/2)^d\) converge narrowly to \(P\mu\).
For any \(\mu,\nu\in\Ptwo(\Rd)\),
\[
 W_2(P\mu,P\nu)\le\liminf_{n\to\infty}
        \tdist{n}(r_n^\mu\,dx,r_n^\nu\,dx),\qquad
 \tdist{n}(f_n^\mu\,dx,f_n^\nu\,dx)\le W_2(\mu,\nu).
\]
\end{proposition}

\begin{proof}
We first control the smoothed inputs. Compactly supported capped densities
then bound the minimum from above. The resulting moment and power bounds
give a capped limit, which we identify by its transport cost.

\smallskip\noindent\emph{Smoothness and moments of the inputs.}
Fix \(\mu\) and write \(f_n=f_n^\mu\) and \(r_n=r_n^\mu\).
The density \(f_n\) is the convolution of \((\pi_n)_\#\mu\) with the
periodization of the centered Gaussian density of covariance \(n^{-2}I\).
The lattice sums for the kernel and all its derivatives converge uniformly
on a period cube by Gaussian decay. Hence \(f_n\) is smooth and strictly positive.
The function \(U_n\) is continuous at zero and smooth on \((0,\infty)\),
with
\[
 U_n'(z)=\frac{n}{n-1}z^{n-1}+\frac{\log z+1}{n}.
\]
This derivative has positive slope and ranges over \(\mathbb R\).
Proposition~\ref{prop:smooth-minimizers} gives the unique minimizer \(r_n\).

With \(i_n\) as in Lemma~\ref{lem:limit-transport-cost}, put
\(Y_n=i_n(\pi_n(X+Z/n))\), using the same \(X,Z\) for all \(n\).
Almost surely \(X+Z/n\) eventually belongs to the centered cube, so
\(Y_n\to X\). Since the centered representative is nearest to the origin in
its class, \(|Y_n|\le |X+Z/n|\). Thus the lifted inputs converge narrowly
to \(\mu\) and have uniformly bounded second moments, by
\(\mathbb E|X+Z/n|^2=\mathbb E|X|^2+d/n^2\).

\smallskip\noindent\emph{Recovery by compactly supported capped densities.}
Fix \(a\,dx\in\capset\), and let \(B_R\) denote the ball of radius \(R\)
about zero. Fix a ball \(B\) about zero of volume two. For \(B_R\supset B\),
put
\[
 m_R=\int_{B_R^c}a\,dx,\qquad
 h=\frac{(1-a)\mathbf{1}_B}{\int_B(1-a)\,dx},\qquad
 a_R=a\mathbf{1}_{B_R}+m_R h .
\]
The denominator in \(h\) is at least one, so \(m_R h\le(1-a)\mathbf{1}_B\).
Thus \(a_R\) is capped and has mass one. Keep the mass on \(B_R\) fixed
and couple the remaining mass by the product measure
\(\mathbf{1}_{B_R^c}(x)a(x)\,dx\,h(y)\,dy\). Since
\(|x-y|^2\le 2|x|^2+2|y|^2\), we obtain
\[
 W_2^2(a\,dx,a_R\,dx)
 \le 2\int_{B_R^c}|x|^2a(x)\,dx+2m_R\sup_{y\in B}|y|^2
 \longrightarrow 0 .
\]
For fixed \(R\) and all sufficiently large \(n\), the support of \(a_R\)
lies inside the centered cube. Its quotient density is then bounded by one.
Its power term is at most \(1/(n-1)\) and its entropy term is nonpositive.
Coupling \(\pi_n(X+Z/n)\) to \(\pi_n(X)\) costs at most \(d/n^2\) in
squared distance. Since \(\pi_n\) is \(1\)-Lipschitz, the triangle
inequality gives
\[
 \tdist{n}\bigl(f_n\,dx,(\pi_n)_\#(a_R\,dx)\bigr)
 \le \frac{\sqrt d}{n}+W_2(\mu,a_R\,dx).
\]
Let \(e_n\) denote the minimum of the resolvent functional for \(f_n\)
with energy \(U_n\). Testing with the quotient of \(a_R\,dx\) at fixed
\(R\) gives \(\limsup_{n\to\infty}e_n\le\tfrac12 W_2^2(\mu,a_R\,dx)\).
Taking \(a\,dx=P\mu\) and letting \(R\to\infty\) gives
\begin{equation}\label{eq:limit-recovery}
 \limsup_{n\to\infty}e_n\le \tfrac12 W_2^2(\mu,P\mu).
\end{equation}

\smallskip\noindent\emph{Tightness and the limiting density.}
Jensen's inequality for the probability volume \(dx/n^d\) gives
\(\int_{\torus{n}} r_n\log r_n\,dx\ge-d\log n\).
By \eqref{eq:limit-recovery}, there is a constant \(C>0\), independent of
\(n\), such that
\[
 \tfrac12\tdist{n}^2(f_n\,dx,r_n\,dx)
 +\frac{1}{n-1}\int_{\torus{n}}r_n^n\,dx
 \le e_n+\frac{d\log n}{n}\le C .
\]
Write \(\lambda_n=(i_n)_\#(r_n\,dx)\).
Since \(|i_n(u)|=d_{\torus{n}}(u,0)\) for \(u\in\torus{n}\),
\[
 \left(\int_{\Rd}|x|^2\,d\lambda_n(x)\right)^{1/2}
 =\tdist{n}(r_n\,dx,\delta_0)
 \le \tdist{n}(r_n\,dx,f_n\,dx)+\tdist{n}(f_n\,dx,\delta_0).
\]
The first term is bounded by the energy estimate and the second by the
input moment bound. Hence \((\lambda_n)\) is tight, and lower semicontinuity
of the second moment gives a finite second moment for every narrow
subsequential limit \(\eta\).

The density of \(\lambda_n\) equals \(r_n\circ\pi_n\) on the centered
cube and vanishes outside it. Its \(n\)-th power thus integrates to at
most \(C(n-1)\).
For every nonnegative \(\phi\in C_c(\Rd)\), H\"older's inequality gives
\[
 \int\phi\,d\lambda_n
 \le [C(n-1)]^{1/n}
      \left(\int_{\Rd}\phi^{n/(n-1)}\,dx\right)^{(n-1)/n}.
\]
The first factor tends to one, and the second tends to \(\int_{\Rd}\phi\,dx\)
by dominated convergence. Thus \(\int\phi\,d\eta\le\int\phi\,dx\) for every
such \(\phi\), so \(\eta\le dx\) and \(\eta\in\capset\).

\smallskip\noindent\emph{Identification and comparison.}
On any subsequence with \(\lambda_n\) converging narrowly to \(\eta\),
apply Lemma~\ref{lem:limit-transport-cost} to \(f_n\,dx\) and \(r_n\,dx\).
The power term is nonnegative and the entropy term is at least
\(-d\log(n)/n\). Together with \eqref{eq:limit-recovery} this gives,
along that subsequence,
\[
 \tfrac12 W_2^2(\mu,\eta)
 \le \liminf_{n\to\infty}\tfrac12\tdist{n}^2(f_n\,dx,r_n\,dx)
 \le \liminf_{n\to\infty}e_n
 \le \tfrac12 W_2^2(\mu,P\mu).
\]
Since \(\eta\in\capset\), uniqueness in Theorem~\ref{thm:existence}
gives \(\eta=P\mu\). Tightness now gives narrow convergence of the full
sequence. Applying Lemma~\ref{lem:limit-transport-cost} to the two output
laws \(r_n^\mu\,dx,r_n^\nu\,dx\) gives the first distance inequality.
For the second, take any coupling \((X,Y)\) of \(\mu,\nu\) and use a
single \(Z\) independent of the pair. The distance between
\(\pi_n(X+Z/n)\) and \(\pi_n(Y+Z/n)\) is at most \(|X-Y|\).
Taking the mean square and then the infimum over couplings gives the
input bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix \(d\ge2\) and \(\mu,\nu\in\Ptwo(\Rd)\), allowing either or both
inputs to be singular. We integrate the speed estimate between their
smoothed endpoints and pass the resulting distance bound to the limit.

\smallskip\noindent\emph{The periodic endpoint estimate.}
Fix \(n\ge2\) and take \(U=U_n\) from Proposition~\ref{prop:diagonal}.
For \(z>0\), its pressure and second derivative satisfy
\[
 \prU(z)=z^n+\frac{z}{n}>0,\qquad
 z^2 U_n''(z)=n z^n+\frac{z}{n}\ge\prU(z).
\]
In particular \(z^2U_n''(z)\ge(1-1/d)\prU(z)\). The two Gaussian
convolutions \(f_n^\mu,f_n^\nu\) are smooth positive densities on
\(\torus{n}\). Proposition~\ref{prop:smooth-minimizers} gives a
displacement interpolation \(f_t\) from \(f_0=f_n^\mu\) to
\(f_1=f_n^\nu\). Its length on \([0,1]\) is
\(\tdist{n}(f_n^\mu\,dx,f_n^\nu\,dx)\), and it extends to a smooth
positive path on an open interval containing \([0,1]\).
On that interval the same proposition gives a smooth positive family
\(r_t=\res{n}{U_n}f_t\). Each \(T_t=\Id+\nabla U_n'(r_t)\) has
positive-definite derivative and induces a diffeomorphism carrying
\(r_t\,dx\) to \(f_t\,dx\). The interval estimate of
Theorem~\ref{thm:speed} and the length of the interpolation give
\[
 \tdist{n}(r_n^\mu\,dx,r_n^\nu\,dx)
 \le\int_0^1 |(f_\cdot\,dx)'|(t)\,dt
 =\tdist{n}(f_n^\mu\,dx,f_n^\nu\,dx).
\]

\smallskip\noindent\emph{The Euclidean distance bound.}
We apply Proposition~\ref{prop:diagonal} to the outputs for the first
inequality below and to the inputs for the last. The periodic endpoint
estimate gives the middle inequality.
\begin{align*}
 W_2(P\mu,P\nu)
 &\le \liminf_{n\to\infty}\tdist{n}(r_n^\mu\,dx,r_n^\nu\,dx)\\*
 &\le \liminf_{n\to\infty}\tdist{n}(f_n^\mu\,dx,f_n^\nu\,dx)
 \le W_2(\mu,\nu).\qedhere
\end{align*}
\end{proof}

\end{document}